\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Conditional expectations onto intermediate von Neumann algebras: a criterion with the modular operator, crossed products by locally compact groups, a Galois correspondence for compact groups, and the splitting theorem of Ge and Kadison},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cT}{\mathcal T}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\nn}{\mathfrak n}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\vnt}{\mathbin{\overline{\otimes}}}
\newcommand{\III}{\mathrm{III}}
\newcommand{\eps}{\varepsilon}

\title{Conditional expectations onto\\ intermediate von Neumann algebras:\\ a criterion with the modular operator,\\ crossed products by locally compact groups,\\ a Galois correspondence for compact groups,\\ and the splitting theorem of Ge and Kadison}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(N\subseteq M\) be von Neumann algebras, let \(T\) be a faithful normal semifinite operator valued weight from \(M\) to~\(N\), and let \(J\) and \(\Delta\) be the modular conjugation and the modular operator of a weight \(\varphi\circ T\), where \(\varphi\) is a faithful normal semifinite weight on~\(N\). We prove: if the operators \(\Delta^{it}\) belong to the
von Neumann algebra that is generated by \(N\) and \(JNJ\), then every von Neumann algebra \(L\) between \(N\) and \(M\) on which \(T\) is semifinite is the range of a normal conditional expectation \(F\) of \(M\) with \(T\circ F=T\). For irreducible inclusions of factors of discrete type with separable predual this is a theorem of Izumi, Longo and Popa.

We apply it to crossed products. Let a locally compact group \(G\) act on a von Neumann algebra \(A\) such that the relative commutant of \(A\) in \(A\rtimes G\) is the centre of~\(A\). The von Neumann algebras between \(A\) and \(A\rtimes G\) that are the range of a normal conditional expectation correspond to the strongly continuous families
\((z_t)_{t\in G}\) of projections in the centre of \(A\) with \(z_e=1\), \(z_{t^{-1}}=\alpha_t^{-1}(z_t)\) and \(z_s\alpha_s(z_t)\le z_{st}\), and the expectation maps \(x\lambda(t)\) to \(xz_t\lambda(t)\). For discrete groups this is due to Cameron and Smith, and for factors~\(A\) to Boutonnet and Brothier. Cameron and Smith asked for a direct proof that the last formula defines a bounded map. For discrete groups such a proof is contained in work of McKee, Pourshahami, Todorov and Turowska on multipliers. We show
directly, for all locally compact groups, that this map is completely positive.

Let a compact group \(G\) act faithfully on \(M\), and let a group \(\cT\) of automorphisms commute with \(G\) and fix only the numbers in the relative commutant of the fixed point algebra~\(M^G\). We show that the algebras between \(M^G\) and \(M\) that are invariant under \(\cT\) are exactly the fixed point algebras of the closed subgroups of~\(G\). Kishimoto proved this in 1977 for algebras that are also invariant under~\(G\), which gives only the normal subgroups. For separable preduals the case \(\cT=\{\id\}\) is the theorem of Izumi, Longo and Popa, and the general case can be deduced from it.

The same comparison of modular operators gives a short proof of the splitting theorem of Ge and Kadison: if \(N\) is a factor, then every von Neumann algebra between \(N\otimes1\) and \(N\vnt B\) is of the form \(N\vnt B_0\).
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{A criterion}

Let \(N\subseteq M\) be von Neumann algebras with the same unit. We write \(P(M)\) for the set of all faithful normal semifinite weights on \(M\), and \(P(M,N)\) for the set of all faithful normal semifinite operator valued weights from \(M\) to \(N\) in the sense of Haagerup~\cite{Haa79a}. The faithful normal conditional expectations of \(M\) onto \(N\)
are the elements \(T\) of \(P(M,N)\) with \(T(1)=1\). Let \(L\) be a von Neumann algebra with \(N\subseteq L\subseteq M\). When is \(L\) the range of a normal conditional expectation of~\(M\)?

Izumi, Longo and Popa asked in 1998 whether this is always so if \(N'\cap M=\CC\) and if there is a normal conditional expectation of \(M\) onto \(N\) \cite[Section~1]{ILP98}. Tomatsu found counterexamples. They come from actions of the compact quantum group \(SU_q(2)\) \cite[Example~3.13]{Tom09}. We give a sufficient condition for arbitrary
inclusions.

Let \(T\in P(M,N)\) and \(\varphi\in P(N)\). Then \(\varphi\circ T\in P(M)\). Let \(J\) and \(\Delta\) be the modular conjugation and the modular operator of \(\varphi\circ T\) on its Hilbert space~\(H\). We say that \(T\) is \emph{semifinite on} \(L\) if the restriction of \(T\) to \(L_+\) belongs to \(P(L,N)\). If \(T\) is a conditional expectation, then it is
semifinite on every~\(L\).

\begin{maintheorem}\label{thm:A}
Suppose that all operators \(\Delta^{it}\), \(t\in\RR\), belong to the von Neumann algebra on \(H\) that is generated by \(N\) and \(JNJ\). Let \(L\) be a von Neumann algebra with \(N\subseteq L\subseteq M\) on which \(T\) is semifinite. Then there is a normal conditional expectation \(F\) of \(M\) onto \(L\) with \(T\circ F=T\).
\end{maintheorem}

The hypothesis does not depend on~\(\varphi\) (Remark~\ref{r:hypothesis}). For \(N=\CC\) it says that the weight \(\varphi\circ T\) is a trace. The commutant of \(N\cup JNJ\) is \(N'\cap M_1\), where \(M_1=JN'J\) is the basic extension of~\(M\), and \(\Ad\Delta^{it}\) is on this algebra the modular automorphism group of the operator valued weight
\(T\circ\widehat T\) from \(M_1\) to \(N\), where \(\widehat T\in P(M_1,M)\) is dual to~\(T\). So the hypothesis says that this group is trivial. In this form it is in the paper of Izumi, Longo and Popa. They proved Theorem~\ref{thm:A} for factors \(N\) and \(M\) with separable predual and \(N'\cap M=\CC\), if \(T\) is a conditional expectation and the inclusion is of
discrete type \cite[Theorem~3.9 and Corollary~3.11]{ILP98}. Their proof uses the decomposition of \(L^2(M)\) into irreducible bimodules. We compare the modular operators of \(\varphi\circ T\) and of its restriction to \(L\) on one Hilbert space. In Section~\ref{sec:proof} we prove a more general form, in which a group of automorphisms is given and \(L\) is
invariant under this group. We use it for Theorem~\ref{thm:G}.

\subsection{Crossed products}

Let \(\alpha\) be an action of a locally compact group \(G\) on a von Neumann algebra \(A\), let \(S=A\rtimes_\alpha G\) be the crossed product, and let \(\pi(x)\), \(x\in A\), and \(\lambda(t)\), \(t\in G\), be the canonical elements of~\(S\). There is a canonical operator valued weight \(T\in P(S,\pi(A))\), for which \(\varphi\circ\pi^{-1}\circ T\) is
the dual weight of \(\varphi\in P(A)\) \cite[Theorem~3.1]{Haa78b}. We write \(Z(A)\) for the centre of~\(A\).

\begin{maintheorem}\label{thm:B}
Let \((z_t)_{t\in G}\) be a strongly continuous family of projections in \(Z(A)\) with
\begin{equation}\label{e:family}
z_e=1,\qquad z_{t^{-1}}=\alpha_t^{-1}(z_t),\qquad z_s\,\alpha_s(z_t)\le z_{st}\qquad(s,t\in G).
\end{equation}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a normal conditional expectation \(F\) of \(S\) onto a von Neumann algebra \(L\) with
\begin{equation}\label{e:F}
F(\pi(x)\lambda(t))=\pi(xz_t)\lambda(t)\qquad(x\in A,\ t\in G).
\end{equation}
The algebra \(L\) contains \(\pi(A)\), and it is the \(\sigma\)-weakly closed linear span of the elements \(\pi(xz_t)\lambda(t)\). We have \(T\circ F=T\), and \(T\) is semifinite on~\(L\).
\item Suppose that \(\pi(A)'\cap S=\pi(Z(A))\). For a von Neumann algebra \(L\) with \(\pi(A)\subseteq L\subseteq S\) the following are equivalent: \(L\) is the range of a normal conditional expectation of~\(S\); \(T\) is semifinite on~\(L\); \(L\) belongs to a family \((z_t)\) as in~\textup{(a)}. In this case the expectation and the family are determined by~\(L\).
\end{enumerate}
\end{maintheorem}

For discrete groups \(T\) is a conditional expectation, and the hypothesis in (b) says that all \(\alpha_t\) with \(t\ne e\) are properly outer. So (b) describes all algebras between \(\pi(A)\) and \(S\) in this case. This is a theorem of Cameron and Smith \cite[Theorem~3.3]{CS16}. Before them H.~Choda considered, for countable groups and separable preduals, the algebras that are the range of a normal conditional expectation. If \(A\) is a factor, then they correspond to the subgroups of~\(G\). For arbitrary \(A\) this is so for those algebras that are invariant under a group of automorphisms of \(S\) that maps \(\pi(A)\) onto itself, fixes all \(\lambda(t)\) and is ergodic on \(\pi(Z(A))\) \cite[Theorem~3 and Corollary~4]{Cho78}. That the conditional expectation always exists was proved, for separable preduals, by Izumi, Longo and Popa if \(A\) is a factor \cite[Theorem~3.13]{ILP98} and by Aoi if \(A\) is abelian \cite[Theorem~1.1]{Aoi03}.

Cameron and Smith use Takesaki's theorem: the modular automorphism group of a dual weight leaves \(L\) invariant. In the same way Katayama found the conditional expectation for open subgroups of locally compact groups \cite[Proposition~3.8]{Kat81}. Cameron and Smith write that a simple proof that \eqref{e:F} is completely positive would be interesting and that they could not show by direct methods that the map is bounded \cite[Remark~3.5]{CS16}. For discrete groups such a proof is contained in the work of McKee, Pourshahami, Todorov and Turowska on multipliers. In their language \eqref{e:family} says that the projections \(z_t\), as subsets of the spectrum of \(Z(A)\), form a subgroupoid, and by \cite[Theorems~3.16 and~5.9]{MPTT22} the map \eqref{e:F} is then completely positive on the reduced \(C^*\)-crossed product. In Section~\ref{sec:crossed} we give a direct proof for all locally compact groups. The idea is the same: the elements \(\alpha_r^{-1}(z_{rs^{-1}})\) are, at every point of the spectrum of \(Z(A)\), the matrix of an equivalence relation on~\(G\), and such a matrix is positive. The maps that belong in this way to a positive definite function on \(G\) are due to Haagerup \cite[Theorem~3.1]{Haa78b}.

If \(A\) is a factor, then every \(z_t\) is \(0\) or \(1\), and \eqref{e:family} says that the set \(K\) of all \(t\) with \(z_t=1\) is a subgroup. It is open, because the family is continuous, and \(L\) is generated by \(\pi(A)\) and \(\lambda(K)\). In this case Boutonnet and Brothier proved that the algebras in (b) that are the range of a normal conditional expectation are those that belong to the open subgroups \cite[Theorems~1.6 and~5.3]{BB18}. They do not consider the condition that \(T\) is semifinite on~\(L\). For \(L=\pi(A)\) the theorem says that there is a normal conditional expectation of \(S\) onto \(\pi(A)\) only if \(G\) is discrete. This was shown by Katayama \cite[Theorem~3.1]{Kat81}. If \(G\) is not discrete, then there
are in general many other algebras between \(\pi(A)\) and \(S\), for example those that are generated by \(\pi(A)\) and \(\lambda(K)\) with closed subgroups \(K\) that are not open. By Theorem~\ref{thm:B} they are not the range of a normal conditional expectation. Boutonnet and Brothier conjecture that there are no others if \(A\) is a factor and \(\pi(A)'\cap S=\CC\) \cite[Conjecture~1.3]{BB18}. For totally disconnected groups with a countable base and separable \(A_*\) this is true by theorems of Boutonnet and Brothier \cite[Theorem~1.2]{BB18}, Isono \cite[Theorem~F]{Iso25} and Nishihara \cite[Theorem~1.17]{Nis26}, and for flows on factors of type \(\mathrm{II}_1\) by two theorems of Houdayer and Marrakchi \cite[Theorems~5.26 and~7.14]{HM26}.

If \(T\) is semifinite on an algebra, then it is semifinite on every larger one: if \(e_i\) is an increasing net of positive elements of the smaller algebra with the supremum \(1\) for which \(T(e_i^2)\) is bounded, then \(xe_i\to x\) and \(T(e_ix^*xe_i)\) is bounded for all~\(x\). So (b) also describes all von Neumann algebras between \(A\rtimes_\alpha K\) and \(S\) for an open subgroup \(K\) of~\(G\). If \(A\) is a factor, then they are the algebras \(A\rtimes_\alpha H\) with the subgroups \(H\) that contain~\(K\). For compact \(K\) and separable preduals the last statement is due to Boutonnet and Brothier \cite[Theorem~1.7]{BB18}.

\subsection{Compact groups}

Let \(\alpha\) be an action of a compact group \(G\) on a von Neumann algebra~\(M\). For a closed subgroup \(K\) of \(G\) let \(M^K\) be the algebra of all \(x\in M\) with \(\alpha_t(x)=x\) for \(t\in K\).

\begin{maintheorem}\label{thm:G}
Let \(\alpha_t\ne\id\) for \(t\ne e\). Let \(\cT\) be a group of automorphisms of \(M\) that commute with all \(\alpha_t\), and suppose that the numbers are the only elements of \((M^G)'\cap M\) that are fixed by all \(\tau\in\cT\). Then \(K\mapsto M^K\) is a bijection of the set of all closed subgroups of \(G\) onto the set of all von Neumann algebras \(L\) with
\(M^G\subseteq L\subseteq M\) and \(\tau(L)=L\) for all \(\tau\in\cT\). The map \(x\mapsto\int_K\alpha_k(x)\,dk\) is the only normal conditional expectation of \(M\) onto \(M^K\) that commutes with all \(\tau\in\cT\).
\end{maintheorem}

If \((M^G)'\cap M=\CC\), then we can take \(\cT=\{\id\}\), and we get all von Neumann algebras between \(M^G\) and~\(M\). For algebras with separable predual this is the theorem of Izumi, Longo and Popa \cite[Theorem~3.15]{ILP98}. Pairs \((\alpha,\cT)\) as in the theorem occur in the theory of the chemical potential of Araki, Haag, Kastler and Takesaki \cite{AHKT77}. There
\(M\) is generated by field operators, \(G\) comes from the gauge group, and \(\cT\) is generated by a translation in space or in time \cite[Section~4]{Kis77}. For ergodic groups \(\cT\) Kishimoto proved that the algebras between \(M^G\) and \(M\) that are invariant under \(\cT\) and under \(G\) correspond to the closed normal subgroups of~\(G\), and he remarks that
the restriction to normal subgroups is not satisfactory \cite[Theorem~7 and the remark after it]{Kis77}. H.~Choda has a theorem of this kind for countable discrete groups \(G\) of properly outer automorphisms and a commuting group \(\cT\) that is ergodic on the centre of~\(M\). If \((M^G)'\) has a faithful normal conditional expectation onto \(M'\), for example if \(G\) is finite, then the subgroups of \(G\) correspond to those \(\cT\)-invariant algebras \(L\) between \(M^G\) and \(M\) for which \((M^G)'\) has a faithful normal conditional expectation onto~\(L'\) \cite[Theorem~6 and Remark~2]{Cho78}. We know no source for Theorem~\ref{thm:G}. If \(M_*\) is separable, it can also be deduced from the theorem of Izumi, Longo and Popa: one replaces \(\cT\) by a countable dense subgroup, tensors \(M\) with a factor of type \(\mathrm{II}_1\) on which this group acts by outer automorphisms, and
passes to the crossed product with this group. The following corollary is the counterpart of \cite[Theorem~3]{Cho78} for compact groups. For \(\cT=\{\id\}\) and separable preduals Boutonnet and Brothier deduce it from the theorem of Izumi, Longo and Popa \cite[Remark~1.4]{BB18}.

\begin{maincorollary}\label{cor:G}
Let \(\alpha\) and \(\cT\) be as in Theorem~\textup{\ref{thm:G}}. Then \(K\mapsto M\rtimes_\alpha K\) is a bijection of the set of all closed subgroups of \(G\) onto the set of all von Neumann algebras \(R\) with \(\pi(M)\subseteq R\subseteq M\rtimes_\alpha G\) that are invariant under the automorphisms of \(M\rtimes_\alpha G\) that belong to \(\tau\in\cT\).
\end{maincorollary}

\subsection{Tensor products}

\begin{maintheorem}[Ge, Kadison]\label{thm:C}
Let \(N\) be a factor, let \(B\) be a von Neumann algebra, and let \(L\) be a von Neumann algebra with \(N\otimes1\subseteq L\subseteq N\vnt B\). Then \(L=N\vnt B_0\), where \(B_0\) is the algebra of all \(b\in B\) with \(1\otimes b\in L\).
\end{maintheorem}

This is the main theorem of \cite{GK96}. The proof of Ge and Kadison treats the types of factors one after the other, and for the types \(\mathrm{II}_1\) and \(\III\) it obtains slice maps as limits of averages over unitary elements of~\(N\). Str\u{a}til\u{a} and Zsid\'o extended the theorem to algebras \(N\) that are not factors \cite{SZ99}. In Section~\ref{sec:splitting} we deduce Theorem~\ref{thm:C} from the first lemma in the proof of Theorem~\ref{thm:A} and Tomita's theorem, without a distinction of types.

\medskip
Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:G} and~\ref{thm:C} and Corollary~\ref{cor:G} are also in Sections~2.3 and~2.4 of our book~\cite{CP26}. This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. No human has checked it.

\section{The modular operators of an intermediate algebra}\label{sec:proof}

\subsection{Notation and facts}

Let \(\psi\in P(M)\). We write \(\nn_\psi=\{x\in M:\psi(x^*x)<\infty\}\), and we denote by \(\Lambda_\psi\) the canonical map of \(\nn_\psi\) into the Hilbert space \(H_\psi\) of~\(\psi\). So \(\langle\Lambda_\psi(x),\Lambda_\psi(y)\rangle=\psi(y^*x)\), and \(M\) acts on \(H_\psi\) with \(a\Lambda_\psi(x)=\Lambda_\psi(ax)\). If \(a\in M\) is entire for
the modular automorphism group \(\sigma^\psi\), then
\begin{equation}\label{e:right}
\Lambda_\psi(xa)=J_\psi\,\sigma^\psi_{i/2}(a)^*J_\psi\,\Lambda_\psi(x)\qquad(x\in\nn_\psi).
\end{equation}
For \(T\in P(M,N)\) and \(\varphi\in P(N)\) the group \(\sigma^{\varphi\circ T}\) extends \(\sigma^\varphi\), and \(T\) is determined by \(\varphi\circ T\) \cite[Theorem~4.7 and Lemma~4.8]{Haa79a}. For \(\varphi,\chi\in P(N)\) the Connes cocycles satisfy \([D(\varphi\circ T):D(\chi\circ T)]_t=[D\varphi:D\chi]_t\).

By Haagerup's theory of the standard form \cite{Haa75} we can identify the spaces \(H_\psi\) of all \(\psi\in P(M)\) with one Hilbert space \(H=L^2(M)\) in such a way that they have the same modular conjugation~\(J\), and every automorphism \(\tau\) of \(M\) has a canonical unitary implementation \(U(\tau)\) on~\(H\). It commutes with~\(J\), and by \cite[Lemma~2.11]{Haa78a}
\begin{equation}\label{e:implementation}
U(\tau)\Lambda_\psi(x)=\Lambda_{\psi\circ\tau^{-1}}(\tau(x))\qquad(x\in\nn_\psi).
\end{equation}
The space for the algebra \(M_2(M)\) of the \(2\times2\) matrices is the space \(M_2(H)\) of the matrices with entries in \(H\), on which \(M_2(M)\) acts by the multiplication of matrices. Its modular conjugation is \((\xi_{jk})\mapsto(J\xi_{kj})\). For \(\psi_1,\psi_2\in P(M)\) and the weight \(x\mapsto\psi_1(x_{11})+\psi_2(x_{22})\) on \(M_2(M)\) the
canonical map is \(x\mapsto(\Lambda_{\psi_k}(x_{jk}))_{jk}\). By the definition of the Connes cocycles the modular automorphism group of this weight maps the matrix units \(e_{jk}\) to \([D\psi_j:D\psi_k]_t\,e_{jk}\).

\subsection{The first lemma}

Let \(N\subseteq L\subseteq M\), let \(T\in P(M,N)\) be semifinite on \(L\), and let \(\varphi\in P(N)\) and \(\psi=\varphi\circ T\). We write \(\Lambda\), \(J\) and \(\Delta\) for the objects that belong to~\(\psi\). The restriction \(\psi_L\) of \(\psi\) to \(L\) is a faithful normal semifinite weight, because it is the composition of \(\varphi\) with the restriction of~\(T\).
Its Hilbert space is the closure \(H_L\) of \(\Lambda(\nn_\psi\cap L)\) in \(H\), on which \(L\) acts faithfully. Let \(J_L\) and \(\Delta_L\) be the modular conjugation and the modular operator of \(\psi_L\) on~\(H_L\).

\begin{lemma}\label{l:first}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(H_L\) is invariant under \(N\) and \(JNJ\), and \(J_LbJ_L=JbJ\) on \(H_L\) for \(b\in N\).
\item For \(x\in N\cup JNJ\) and \(s\in\RR\) we have \(\Delta_L^{is}x\Delta_L^{-is}=\Delta^{is}x\Delta^{-is}\) on~\(H_L\).
\item The domain of \(\Delta_L^{1/2}\) is contained in the domain of \(\Delta^{1/2}\), and \(J_L\Delta_L^{1/2}\zeta=J\Delta^{1/2}\zeta\) for \(\zeta\) in this domain.
\item If \(\Delta_L^{is}=\Delta^{is}\) on \(H_L\) for all \(s\in\RR\), then there is a normal conditional expectation \(F\) of \(M\) onto \(L\) with \(T\circ F=T\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The groups \(\sigma^\psi\) and \(\sigma^{\psi_L}\) are equal to \(\sigma^\varphi\) on~\(N\). Let \(a\in N\) be entire for \(\sigma^\varphi\). By \eqref{e:right} for both weights
\[
J\sigma^\varphi_{i/2}(a)^*J\Lambda(x)=\Lambda(xa)=J_L\sigma^\varphi_{i/2}(a)^*J_L\Lambda(x)\qquad(x\in\nn_\psi\cap L).
\]
The elements \(\sigma^\varphi_{i/2}(a)^*\) form a \(\sigma\)-weakly dense \(*\)-subalgebra of~\(N\). So (a) is true.

(b) For \(x\in N\) both sides are \(\sigma_s^\varphi(x)\). For \(x=JbJ\) with \(b\in N\) we use (a) twice. On \(H_L\)
\[
\Delta_L^{is}JbJ\Delta_L^{-is}=J_L\Delta_L^{is}b\Delta_L^{-is}J_L=J_L\sigma_s^\varphi(b)J_L=J\sigma_s^\varphi(b)J=\Delta^{is}JbJ\Delta^{-is}.
\]

(c) \(J_L\Delta_L^{1/2}\) is the closure of the map \(\Lambda(x)\mapsto\Lambda(x^*)\) with \(x\in\nn_\psi\cap\nn_\psi^*\cap L\), and \(J\Delta^{1/2}\) is the closure of the same map with \(x\in\nn_\psi\cap\nn_\psi^*\).

(d) For \(x\in\nn_\psi\cap L\) we have \(\Lambda(\sigma^\psi_s(x))=\Delta^{is}\Lambda(x)=\Delta_L^{is}\Lambda(x)=\Lambda(\sigma^{\psi_L}_s(x))\). So \(\sigma_s^\psi(x)=\sigma_s^{\psi_L}(x)\in L\), and it follows that \(\sigma_s^\psi(L)=L\). Since \(\psi\) is semifinite on \(L\), Takesaki's theorem \cite{Tak72} gives a faithful normal conditional
expectation \(F\) of \(M\) onto \(L\) with \(\psi\circ F=\psi\). The composition \(T\circ F\) of \(F\) and the restriction of \(T\) to \(L\) belongs to \(P(M,N)\), and \(\varphi\circ(T\circ F)=\psi\circ F=\varphi\circ T\). So \(T\circ F=T\).
\end{proof}

\subsection{The general form of Theorem~\ref{thm:A}}

\begin{theorem}\label{t:general}
Let \(T\in P(M,N)\) and \(\varphi\in P(N)\), and let \(J\) and \(\Delta\) belong to \(\varphi\circ T\). Let \(\cT\) be a group of automorphisms \(\tau\) of \(M\) with \(\tau(N)=N\) and \(T\circ\tau=\tau\circ T\). Suppose that all \(\Delta^{it}\) belong to the von Neumann algebra that is generated by \(N\), \(JNJ\) and \(U(\cT)\). Let \(L\) be a von Neumann algebra
with \(N\subseteq L\subseteq M\) on which \(T\) is semifinite, and let \(\tau(L)=L\) for all \(\tau\in\cT\). Then there is a normal conditional expectation \(F\) of \(M\) onto \(L\) with \(T\circ F=T\). The projection \(p\) of \(H\) onto the closure of \(\Lambda(\nn\cap L)\), where \(\Lambda\) and \(\nn\) belong to \(\varphi\circ T\), commutes with \(N\), \(JNJ\), \(U(\cT)\) and \(J\), and \(\Lambda(F(x))=p\Lambda(x)\) for \(x\in\nn\).
\end{theorem}

For \(\cT=\{\id\}\) this contains Theorem~\ref{thm:A}.

\begin{proof}
Let \(\cZ\) be the commutant of \(N\cup JNJ\cup U(\cT)\) on~\(H\). By hypothesis \(\cZ\) commutes with \(\Delta\), and \(J\cZ J=\cZ\), because \(J\) commutes with \(U(\cT)\).

\emph{Step 1. The dependence on \(\varphi\).} Let \(\chi\in P(N)\) be another weight. We apply Lemma~\ref{l:first} to the algebras \(M_2(N)\subseteq M_2(L)\subseteq M_2(M)\), to the operator valued weight \(T\otimes\id\) and to the weight \(x\mapsto\varphi(x_{11})+\chi(x_{22})\) on \(M_2(N)\). The Hilbert space is \(M_2(H)\). The subspace for \(M_2(L)\) consists
of the matrices whose first column has its entries in \(H_L\) and whose second column has its entries in the corresponding space for~\(\chi\). By (a) this subspace is invariant under the multiplication by scalar matrices from the right. So the two spaces are equal: \(H_L\) does not depend on~\(\varphi\).

Suppose that \(J\) and the operators \(\Delta^{is}\) leave \(H_L\) invariant. We show that the operators \(v=J_LJ\) and \(u_s=\Delta_L^{is}\Delta^{-is}\) on \(H_L\) do not depend on \(\varphi\) either. Let \(\widetilde J\) and \(\widetilde\Delta\) be the modular objects on \(M_2(H)\). The cocycles \([D(\varphi\circ T):D(\chi\circ T)]_s\) belong to~\(N\). So the group
\(\Ad\widetilde\Delta^{is}\) maps the multiplications by scalar matrices from the left and from the right into \(M_2(N)\) and \(\widetilde JM_2(N)\widetilde J\), and these algebras leave \(M_2(H_L)\) invariant by~(a). By assumption \(\widetilde\Delta^{is}\) maps the matrices in \(M_2(H_L)\) that have only the entry with the index \((1,1)\) into such matrices.
Hence \(\widetilde\Delta^{is}\) leaves \(M_2(H_L)\) invariant, and the same is clear for~\(\widetilde J\). By (a) and (b) the operators on \(M_2(H_L)\) that correspond to \(v\) and \(u_s\) commute with \(M_2(N)\) and with \(\widetilde JM_2(N)\widetilde J\), and in particular with the multiplications by scalar matrices from both sides. So they act on all entries of a matrix by the
same operator on~\(H_L\). For the entry with the index \((1,1)\) this is \(v\) or \(u_s\), and for the entry with the index \((2,2)\) it is the corresponding operator for~\(\chi\).

\emph{Step 2. The automorphisms.} Let \(\tau\in\cT\), and let \(\chi\in P(N)\) be the weight \(y\mapsto\varphi(\tau^{-1}(y))\). Then \(\psi\circ\tau^{-1}=\chi\circ T\). By \eqref{e:implementation} and \(\tau(L)=L\) the operator \(U(\tau)\) carries the objects that belong to \(\varphi\) into those that belong to~\(\chi\). By Step~1 \(U(\tau)\) leaves \(H_L\) invariant,
and it commutes with \(v\) and \(u_s\) if \(J\) and \(\Delta^{is}\) leave \(H_L\) invariant. With Lemma~\ref{l:first}~(a) we see that the projection \(p\) onto \(H_L\) belongs to~\(\cZ\).

\emph{Step 3. \(J\) and \(\Delta^{is}\) leave \(H_L\) invariant.} For \(\Delta^{is}\) this is so because \(p\in\cZ\). Let \(\zeta\) be in the domain of \(\Delta_L^{1/2}\). By Lemma~\ref{l:first}~(c) \(J\Delta^{1/2}\zeta\in H_L\). The projection \(JpJ\) belongs to \(\cZ\) and commutes with~\(\Delta\). So
\(\Delta^{1/2}\zeta=JpJ\Delta^{1/2}\zeta=\Delta^{1/2}JpJ\zeta\), and hence \(\zeta=JpJ\zeta\). These vectors \(\zeta\) are dense in \(H_L\). So \(p\le JpJ\), and then \(JpJ\le p\). Hence \(JpJ=p\).

\emph{Step 4. The end of the proof.} By Lemma~\ref{l:first}~(a) and (b) the unitary operators \(v=J_LJ\) and \(u_s=\Delta_L^{is}\Delta^{-is}\) on \(H_L\) commute with \(N\) and \(JNJ\), and by Step~2 they commute with~\(U(\cT)\). So they belong to \(p\cZ p\), and they commute with~\(\Delta\). It follows that
\[
u_{s+r}=\Delta_L^{is}\,u_r\,\Delta^{-is}=\Delta_L^{is}\Delta^{-is}\,u_r=u_su_r .
\]
So \(u_s=c^{is}\) with a positive, injective, self-adjoint operator \(c\) on \(H_L\) that commutes with~\(\Delta\). Let \(q\) be the spectral projection of \(c\) for an interval \([\frac1n,n]\). On \(qH_L\) the operator \(c\) is bounded with a bounded inverse, and \(\Delta_L=c\Delta\). For \(\zeta\in qH_L\) in the domain of \(\Delta^{1/2}\) we get from
Lemma~\ref{l:first}~(c)
\[
c^{1/2}\Delta^{1/2}\zeta=\Delta_L^{1/2}\zeta=J_LJ\Delta^{1/2}\zeta=v\,\Delta^{1/2}\zeta .
\]
The vectors \(\Delta^{1/2}\zeta\) are dense in \(qH_L\). So \(c^{1/2}\eta=v\eta\) and \(\langle c\eta,\eta\rangle=\|\eta\|^2\) for all \(\eta\in qH_L\), and therefore \(c=1\) on \(qH_L\). This is true for all~\(n\). So \(\Delta_L^{is}=\Delta^{is}\) on \(H_L\), and Lemma~\ref{l:first}~(d) gives the conditional expectation~\(F\). We have seen that \(p\in\cZ\) and \(JpJ=p\), and the formula for \(\Lambda(F(x))\) is a part of Takesaki's theorem.
\end{proof}

\begin{remark}\label{r:hypothesis}
The hypothesis of Theorem~\ref{t:general} does not depend on~\(\varphi\). Let \(\chi\in P(N)\) and \(w_s=[D(\chi\circ T):D(\varphi\circ T)]_s\). This is a unitary element of \(N\), and the modular operator \(\Delta'\) of \(\chi\circ T\) on \(H\) satisfies \(\Delta'^{is}=w_s\,Jw_sJ\,\Delta^{is}\).
\end{remark}

\section{Crossed products}\label{sec:crossed}

\subsection{Notation and facts}

Let \(G\) be a locally compact group with a left Haar measure \(ds\) and the modular function~\(\delta\). On \(L^2(G)\) we use the operators
\[
(\lambda(t)\eta)(s)=\eta(t^{-1}s),\qquad(\varrho(t)\eta)(s)=\delta(t)^{1/2}\eta(st),
\]
and the algebra \(L^\infty(G)\) of the multiplication operators. Let \(\alpha\) be an action of \(G\) on a von Neumann algebra \(A\) on a Hilbert space~\(K\), so that \(t\mapsto\alpha_t(x)\) is \(\sigma\)-weakly continuous for \(x\in A\). The crossed product \(S=A\rtimes_\alpha G\) is the von Neumann algebra on \(L^2(G,K)=K\otimes L^2(G)\) that is generated by the operators
\[
(\pi(x)\xi)(s)=\alpha_s^{-1}(x)\xi(s)\quad(x\in A)\qquad\text{and}\qquad\lambda(t)=1\otimes\lambda(t)\quad(t\in G).
\]
We have \(\lambda(t)\pi(x)\lambda(t)^*=\pi(\alpha_t(x))\). Let \(\beta_t=\alpha_t\otimes\Ad\varrho(t)\). This is an action of \(G\) on \(A\vnt B(L^2(G))\), and
\begin{equation}\label{e:fixed}
S=\{y\in A\vnt B(L^2(G)):\beta_t(y)=y\text{ for all }t\in G\}
\end{equation}
by \cite[Theorem~2.1]{Haa78a}. (There \(\alpha\) is implemented by a unitary representation of \(G\) on~\(K\), but the equation does not depend on the space on which \(A\) acts.) For \(f\in L^\infty(G)\) we have \(\beta_t(f)(s)=f(st)\).

For every continuous positive definite function \(h\) on \(G\) there is a normal completely positive map \(E_h\) of \(S\) into itself with \(E_h(\pi(x)\lambda(t))=h(t)\pi(x)\lambda(t)\). The operator valued weight \(T\) is defined by
\begin{equation}\label{e:T}
T(y)=\sup_hE_h(y)\qquad(y\in S_+),
\end{equation}
where \(h\) runs through an upward directed set of such functions \cite[Theorem~3.1]{Haa78b}.

\begin{lemma}\label{l:functions}
Let \(\beta\) be an action of \(G\) on a von Neumann algebra \(R\) that contains \(L^\infty(G)\) as a von Neumann subalgebra with the same unit, and let \(\beta_t(f)(s)=f(st)\) for \(f\in L^\infty(G)\). Then \(R\) is generated by \(L^\infty(G)\) and the fixed point algebra \(R^\beta\).
\end{lemma}

\begin{proof}
The lemma is known, because an action with such a copy of \(L^\infty(G)\) is dual to a coaction \cite[Section~5]{Nak77}. It is the counterpart for actions of a step in Landstad's characterization of crossed products \cite[Proposition~2.11]{Lan79}. Here is a direct proof. Let \(R_0\) be the von Neumann algebra that is generated by \(L^\infty(G)\) and~\(R^\beta\). Let \(y\in R\), \(h,h'\in C_c(G)\), and let \(V\) be a compact neighbourhood of~\(e\). We choose \(q,k\in C_c(G)\) such that \(q\ge0\), \(\int q(t)\,dt=1\) and \(q=0\)
outside \(V\), and such that \(k(st)=1\) if \(h(s)\ne0\) and \(t\in V\). Then \(\beta_t(k)h=h\) for \(t\in V\). So the element \(y_V=\int q(t)\beta_t(y)\,dt\) satisfies
\[
h'y_Vh=\int_Gq(t)\,h'\beta_t(yk)h\,dt .
\]
The function \((s,r)\mapsto h'(s)q(s^{-1}r)\) belongs to \(C_c(G\times G)\). So there is a compact set \(D\subseteq G\) with the following property: for every \(\eps>0\) there are finitely many functions \(f_j,g_j\in C_c(G)\) that vanish outside \(D\) with
\[
\Bigl|h'(s)q(s^{-1}r)-\sum_jf_j(s)g_j(r)\Bigr|\le\eps\qquad(s,r\in G),
\]
and the first term vanishes too if \(s\notin D\) or \(r\notin D\). We put \(r=st\). Then we see that the elements \(q(t)h'\) and \(\sum_jf_j\beta_t(g_j)\) of \(L^\infty(G)\) differ by at most \(\eps\), and that both are \(0\) if \(t\notin D^{-1}D\). Let \(c\) be the Haar measure of~\(D^{-1}D\). The element
\[
\sum_jf_j\Bigl(\int_G\beta_t(g_jyk)\,dt\Bigr)h=\int_G\sum_jf_j\,\beta_t(g_j)\,\beta_t(yk)h\,dt
\]
differs from \(h'y_Vh\) by at most \(\eps c\,\|y\|\,\|k\|\,\|h\|\). Here the integrals over \(G\) converge in the \(\sigma\)-weak topology, by the inequality of Cauchy and Schwarz and because \(\int\beta_t(|k|^2)\,dt=\int|k(t)|^2\,dt\cdot1\). Their values are fixed by \(\beta\), since \(dt\) is left invariant. So \(h'y_Vh\in R_0\). If \(V\) shrinks to \(e\), then \(y_V\to y\) in the \(\sigma\)-weak
topology. Hence \(h'yh\in R_0\) for all \(h,h'\in C_c(G)\), and so \(y\in R_0\).
\end{proof}

\begin{lemma}\label{l:hypothesis}
Let \(\pi(A)'\cap S=\pi(Z(A))\). Then the hypothesis of Theorem~\ref{thm:A} is satisfied for \(\pi(A)\subseteq S\) and~\(T\).
\end{lemma}

\begin{proof}
Let \(K=L^2(A)\) with the modular conjugation \(J\), let \(u(t)\) be the canonical implementation of \(\alpha_t\), and let \(\varphi\in P(A)\). By \cite[Lemmas~2.8 and~2.12 and Definition~3.1]{Haa78a} the Hilbert space of the dual weight \(\hat\varphi\) is \(L^2(G,K)\), and its modular objects are
\[
(\hat J\xi)(s)=\delta(s)^{-1/2}u(s)^*J\xi(s^{-1}),\qquad(\hat\Delta^{ir}\xi)(s)=\delta(s)^{ir}\Delta_{\varphi\circ\alpha_s,\varphi}^{ir}\,\xi(s),
\]
where the operators \(\Delta_{\varphi\circ\alpha_s,\varphi}^{ir}=[D(\varphi\circ\alpha_s):D\varphi]_r\,\Delta_\varphi^{ir}\) implement the modular automorphism group of \(\varphi\circ\alpha_s\) on~\(A\). The first formula gives \(\hat J\pi(x)\hat J=JxJ\otimes1\) for \(x\in A\). So the commutant of \(\pi(A)\cup\hat J\pi(A)\hat J\) is
\[
\cZ=\pi(A)'\cap(A\vnt B(L^2(G))) .
\]
The action \(\beta\) fixes the elements of~\(\pi(A)\). So \(\cZ\) is invariant under \(\beta\), and it contains \(L^\infty(G)\). By \eqref{e:fixed} its fixed point algebra is \(\pi(A)'\cap S=\pi(Z(A))\). By Lemma~\ref{l:functions} \(\cZ\) is generated by \(\pi(Z(A))\) and \(L^\infty(G)\), and so it is contained in \(Z(A)\vnt L^\infty(G)\). The operator
\(\hat\Delta^{ir}\) commutes with \(Z(A)\vnt L^\infty(G)\), because it multiplies a function \(\xi\) by operators that commute with~\(Z(A)\). So \(\hat\Delta^{ir}\) commutes with \(\cZ\), and it belongs to the von Neumann algebra that is generated by \(\pi(A)\) and \(\hat J\pi(A)\hat J\).
\end{proof}

\subsection{The conditional expectation of a family of projections}

\begin{proof}[Proof of Theorem~\ref{thm:B} \textup{(a)}]
By \eqref{e:family} the linear span of the elements \(\pi(xz_t)\lambda(t)\) is a \(*\)-algebra that contains~\(\pi(A)\). So its \(\sigma\)-weak closure \(L\) is a von Neumann algebra. For \(r,s\in G\) let
\[
k(r,s)=\alpha_r^{-1}(z_{rs^{-1}}).
\]
These are projections in \(Z(A)\), and \eqref{e:family} says that
\begin{equation}\label{e:relation}
k(r,r)=1,\qquad k(s,r)=k(r,s),\qquad k(r,s)\,k(s,q)\le k(r,q)\qquad(r,s,q\in G).
\end{equation}
Let \(r_1,\dots,r_n\in G\). At every point of the spectrum of \(Z(A)\) the matrix \((k(r_i,r_j))_{ij}\) is the matrix of an equivalence relation on \(\{1,\dots,n\}\), and such a matrix is positive: it is the sum over the classes \(C\) of the matrices \(1_C1_C^{\mathrm t}\). So
\[
\langle\zeta,\eta\rangle=\sum_{r,s\in G}\langle k(r,s)\,\zeta(s),\eta(r)\rangle
\]
is a positive form on the space of all functions \(\zeta:G\to K\) with finite support. It defines a Hilbert space~\(K_1\). For \(\zeta\in K\) and \(r\in G\) let \(\zeta_r\in K_1\) be the vector that belongs to the function with the value \(\zeta\) at \(r\) and \(0\) elsewhere. Since the elements \(k(r,s)\) are central, there is a normal representation \(\rho\) of \(A\)
on \(K_1\) with \(\rho(x)\zeta_r=(x\zeta)_r\). We have
\[
\|\zeta_r-\zeta_s\|^2=2\langle(1-k(r,s))\zeta,\zeta\rangle\longrightarrow0\qquad(r\to s),
\]
because \(k(r,s)=k(s,r)=\alpha_s^{-1}(z_{sr^{-1}})\) and \(z_{sr^{-1}}\to1\). So for \(\xi\in C_c(G,K)\) the function \((V\xi)(r)=\xi(r)_r\) is continuous with values in \(K_1\), and \(V\) extends to an isometric operator \(V:L^2(G,K)\to L^2(G,K_1)\). The homomorphism \(\rho\otimes\id\) of \(A\vnt B(L^2(G))\) carries \(\pi(x)\lambda(t)\) into the operator that maps
\(\eta\in L^2(G,K_1)\) to the function \(r\mapsto\rho(\alpha_r^{-1}(x))\eta(t^{-1}r)\). Hence for \(\xi,\eta\in C_c(G,K)\)
\[
\langle(\rho\otimes\id)(\pi(x)\lambda(t))V\xi,V\eta\rangle=\int_G\langle k(r,t^{-1}r)\,\alpha_r^{-1}(x)\,\xi(t^{-1}r),\eta(r)\rangle\,dr=\langle\pi(xz_t)\lambda(t)\xi,\eta\rangle,
\]
because \(k(r,t^{-1}r)=\alpha_r^{-1}(z_t)\). So \(F(y)=V^*(\rho\otimes\id)(y)V\) is a normal, completely positive map of \(S\) into \(L\) that satisfies~\eqref{e:F}. It is the identity on~\(L\). Therefore it is a conditional expectation of \(S\) onto~\(L\).

The maps \(E_h\) in \eqref{e:T} commute with \(F\), since this is true on the elements \(\pi(x)\lambda(t)\). Let \(y\in S_+\), and let \(\omega\) be a positive normal functional on~\(S\). Then
\[
\omega(T(F(y)))=\sup_h\omega(E_h(F(y)))=\sup_h(\omega\circ F)(E_h(y))=(\omega\circ F)(T(y))=\omega(T(y)),
\]
because \(T(y)\) belongs to the extended positive part of \(\pi(A)\), on which \(F\) is the identity. So \(T\circ F=T\). If \(T(y)\) is bounded, then \(T(F(y))\) is bounded. The elements \(y\ge0\) for which \(T(y)\) is bounded span a \(\sigma\)-weakly dense subspace of \(S\), and \(F\) is normal and maps \(S\) onto~\(L\). So \(T\) is semifinite on~\(L\).
\end{proof}

\subsection{The algebras with a conditional expectation}

\begin{proof}[Proof of Theorem~\ref{thm:B} \textup{(b)}]
Suppose that \(L\) is the range of a normal conditional expectation \(F\) of~\(S\). For \(x\in A\) we have
\[
F(\lambda(t))\,\pi(x)=F(\pi(\alpha_t(x))\lambda(t))=\pi(\alpha_t(x))\,F(\lambda(t)).
\]
So \(F(\lambda(t))\lambda(t)^*\) commutes with \(\pi(A)\), and \(F(\lambda(t))=\pi(z_t)\lambda(t)\) with \(z_t\in Z(A)\). We apply \(F\) again and get \(z_t^2=z_t\). An idempotent in an abelian \(C^*\)-algebra is a projection. It is the largest projection \(z\in Z(A)\) with \(\pi(z)\lambda(t)\in L\), since \(F(\pi(z)\lambda(t))=\pi(zz_t)\lambda(t)\). So the family \((z_t)\) is
determined by \(L\), and it determines \(F\) on the elements \(\pi(x)\lambda(t)\) and hence everywhere. The first equation in \eqref{e:family} is clear, the second one is \(F(\lambda(t)^*)=F(\lambda(t))^*\), and the inequality follows from
\[
\pi(z_s\,\alpha_s(z_t))\lambda(st)=\pi(z_s)\lambda(s)\,\pi(z_t)\lambda(t)\in L .
\]
The function \(t\mapsto F(\lambda(t))\) is bounded and \(\sigma\)-weakly continuous, and \(t\mapsto\lambda(t)^*\) is strongly continuous. So \(t\mapsto\pi(z_t)=F(\lambda(t))\lambda(t)^*\) is weakly continuous, and for projections this implies strong continuity. The elements \(\pi(x)\lambda(t)\) span a \(\sigma\)-weakly dense subspace of~\(S\). So their images \(\pi(xz_t)\lambda(t)\)
span a \(\sigma\)-weakly dense subspace of \(L=F(S)\), and \(L\) is the algebra that belongs to the family \((z_t)\) in~(a).

By (a) \(T\) is semifinite on all these algebras. Conversely let \(T\) be semifinite on~\(L\). By Lemma~\ref{l:hypothesis} and Theorem~\ref{thm:A} there is a normal conditional expectation of \(S\) onto~\(L\).
\end{proof}

\begin{example}\label{x:relations}
\emph{Equivalence relations.} Let \(G\) be countable and act freely, by transformations that preserve the null sets, on a \(\sigma\)-finite standard measure space \((X,\mu)\), and let \(A=L^\infty(X,\mu)\). Let \(z_t=1_{X_t}\) be a family with \eqref{e:family}, and let \(\mathcal S\) be the set of all pairs \((p,t^{-1}p)\) with \(t\in G\) and \(p\in X_t\). If we remove a null set from \(X\), then \eqref{e:family} says that
\(\mathcal S\) is an equivalence relation on~\(X\). So the von Neumann algebras between \(L^\infty(X)\) and \(L^\infty(X)\rtimes G\) correspond to the measurable equivalence relations that are contained in the orbit relation, up to null sets. This is the correspondence of Aoi \cite{Aoi03} for this case.
\end{example}

\begin{example}\label{x:flow}
\emph{Flows.} If \(G\) is connected and \(A\) is a factor, then only \(L=S\) remains in Theorem~\ref{thm:B}~(b). For other algebras \(A\) there are more. Let \((F_t)_{t\in\RR}\) be a flow that is built under a function \(h\ge c>0\) on a standard measure space~\(Y\). It acts on the space \(X\) of all pairs \((y,s)\) with \(0\le s<h(y)\), and \(F_t(y,s)=(y,s+t)\) if \(0\le s+t<h(y)\). Let \(G=\RR\), \(A=L^\infty(X)\) and \(\alpha_t(f)=f\circ F_{-t}\). Let \(z_t\) be the characteristic function of the set of all \((y,s)\) with \(0\le s-t<h(y)\). These projections form a family as in Theorem~\ref{thm:B}. As in Example~\ref{x:relations} they belong to an equivalence relation on~\(X\), and its classes are the segments \(\{y\}\times[0,h(y))\) of the orbits. Since \(z_t\ne1\) for \(t\ne0\), the algebra \(L\) contains \(\lambda(t)\) only for \(t=0\). But \(L\ne\pi(A)\), and so \(L\) is not generated by \(\pi(A)\) and some of the elements~\(\lambda(t)\).
\end{example}

\begin{example}\label{x:core}
\emph{Algebras without a conditional expectation.} Let \(A\) be a factor of type \(\III_1\) with separable predual, let \(G=\RR\), and let \(\alpha\) be the modular automorphism group of a faithful normal semifinite weight. Then \(S\) is the continuous core of \(A\), and \(\pi(A)'\cap S=\CC\) by the relative commutant theorem of Connes and Takesaki \cite[Theorem~II.5.1]{CT77}. The algebras that are generated by \(\pi(A)\) and \(\{\lambda(nt):n\in\ZZ\}\) with
\(t>0\) lie strictly between \(\pi(A)\) and~\(S\). The only open subgroup of \(\RR\) is \(\RR\). So by Theorem~\ref{thm:B} the operator valued weight \(T\) is not semifinite on any of these algebras, and none of them is the range of a normal conditional expectation of~\(S\). Hence one cannot leave out in Theorem~\ref{thm:A} that \(T\) is semifinite on~\(L\).
\end{example}

\section{Compact groups}\label{sec:compact}

\subsection{Notation}

Let \(G\) be a compact group with the Haar measure \(dt\) of total mass \(1\), and let \(\alpha\) and \(\cT\) be as in Theorem~\ref{thm:G}. Let \(N=M^G\) and \(E(x)=\int_G\alpha_t(x)\,dt\). This is a faithful normal conditional expectation of \(M\) onto~\(N\).

The automorphisms \(\Ad u\) with unitary elements \(u\) of \(N\) commute with~\(\alpha\). Every von Neumann algebra that contains \(N\) is invariant under them, and every conditional expectation onto such an algebra commutes with them. So we can add them to~\(\cT\). An element of \(M\) that is fixed by all of them belongs to \(N'\cap M\). Therefore we can assume that \(\cT\) is \emph{ergodic} on \(M\):
only the numbers in \(M\) are fixed by all \(\tau\in\cT\).

Let \(S=M\rtimes_\alpha G\) on \(L^2(G,H)\), where \(H=L^2(M)\), and let \(L(G)\) be the von Neumann algebra on \(L^2(G)\) that is generated by the operators~\(\lambda(t)\). For \(\tau\in\cT\) the automorphism \(\tau\otimes\id\) of \(M\vnt B(L^2(G))\) maps \(S\) onto itself, because \(\tau\) commutes with~\(\alpha\). Let \(\eps:L(G)\to L(G)\vnt L(G)\) be the normal homomorphism with
\(\eps(\lambda(t))=\lambda(t)\otimes\lambda(t)\). Every continuous finite dimensional unitary representation \(v\) of \(G\) on a space \(H_v\) extends to a normal representation of \(L(G)\) with \(v(\lambda(t))=v(t)\), and \((v\otimes w)\circ\eps\) is the extension of \(v\otimes w\).

A \emph{multiplet} of type \(v\) is a linear map \(x:H_v\to M\) with \(\alpha_t(x(\zeta))=x(v(t)\zeta)\) for \(\zeta\in H_v\) and \(t\in G\). For \(y\in M\) and \(\eta\in H_v\) the map \(\zeta\mapsto\int\langle\zeta,v(t)\eta\rangle\,\alpha_t(y)\,dt\) is a multiplet of type~\(v\). So by the theorem of Peter and Weyl the ranges of all multiplets span a \(\sigma\)-weakly dense subspace of~\(M\). If \(v\) is
irreducible, then every multiplet \(x\ne0\) of type \(v\) is injective.

\begin{lemma}\label{l:ergodic}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The elements of \(S\) that are fixed by all \(\tau\otimes\id\) with \(\tau\in\cT\) are those of \(1\otimes L(G)\). If such an element commutes with \(\pi(M)\), then it is a number.
\item For every irreducible \(v\) there is a multiplet \(x\ne0\) of type~\(v\).
\item Let \(u(t)\) be the canonical implementation of \(\alpha_t\) on~\(H\). There is an injective normal homomorphism \(\Theta\) of \(S\) into \(B(H)\) with \(\Theta(\pi(x))=x\) and \(\Theta(\lambda(t))=u(t)\). The commutant of \(JNJ\) is \(\Theta(S)\), and the commutant of \(N\cup JNJ\cup U(\cT)\) is \(\Theta(1\otimes L(G))=u(G)''\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An element of \(M\vnt B(L^2(G))\) that is fixed by all \(\tau\otimes\id\) is of the form \(1\otimes b\). By \eqref{e:fixed} it belongs to \(S\) if and only if \(b\) commutes with all \(\varrho(t)\), that is, \(b\in L(G)\). Let \(b\in L(G)\) commute with \(\pi(M)\). Then \(b\) commutes with the functions \(s\mapsto\omega(\alpha_s^{-1}(x))\), \(x\in M\), \(\omega\in M_*\). They are
continuous and separate the points of \(G\), because \(\alpha_t\ne\id\) for \(t\ne e\). By the theorem of Stone and Weierstrass they generate \(L^\infty(G)\). So \(b\) belongs to \(L(G)\cap L^\infty(G)=\CC\).

(b) Let \(e=\int\lambda(t)\,dt\), and let \(q\in L(G)\) be the central projection that belongs to the representation \(\bar v\) conjugate to~\(v\). The central supports of \(e\) and \(q\) in \(S\) are fixed by the automorphisms \(\tau\otimes\id\). So by (a) they are \(1\), and \(eSq\ne0\). The elements \(\pi(x)\lambda(t)\) span a dense subspace of \(S\), and \(q\) commutes with \(\lambda(t)\). So there is an \(x\in M\) with
\[
0\ne e\pi(x)q=\int_G\pi(\alpha_t(x))\lambda(t)q\,dt .
\]
The coefficients of \(t\mapsto\lambda(t)q\) are linear combinations of the functions \(t\mapsto\langle\zeta,v(t)\eta\rangle\) with \(\zeta,\eta\in H_v\). So one of the multiplets \(\zeta\mapsto\int\langle\zeta,v(t)\eta\rangle\,\alpha_t(x)\,dt\) is not~\(0\).

(c) The functions \(s\mapsto u(s)^*\eta\), \(\eta\in H\), form a closed subspace of \(L^2(G,H)\) that is invariant under \(S\), and \(\pi(x)\) and \(\lambda(t)\) map the function that belongs to \(\eta\) to those that belong to \(x\eta\) and \(u(t)\eta\). This gives a normal homomorphism \(\Theta\) with the two properties. We have \(\Theta\circ(\tau\otimes\id)=\Ad U(\tau)\circ\Theta\) on \(S\) for \(\tau\in\cT\), because \(U(\tau)\)
commutes with~\(u(t)\). So the kernel of \(\Theta\) is \(S(1-z)\) with a central projection \(z\ne0\) that is fixed by all \(\tau\otimes\id\). By (a) \(z=1\), and \(\Theta\) is injective.

Since \(N=M\cap u(G)'\), the algebra \(N'\) is generated by \(M'\) and~\(u(G)\). The operators \(u(t)\) commute with~\(J\). So \((JNJ)'=JN'J\) is generated by \(M\) and \(u(G)\), and this is~\(\Theta(S)\). An element \(\Theta(y)\) of this algebra commutes with \(U(\cT)\) if and only if \(y\) is fixed by all \(\tau\otimes\id\), that is, \(y\in1\otimes L(G)\) by~(a). The elements of \(u(G)''\) also commute with~\(N\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:G}}

It is clear that \(N\subseteq M^K\subseteq M\) and \(\tau(M^K)=M^K\) for a closed subgroup \(K\) and \(\tau\in\cT\). Now let \(L\) be a von Neumann algebra with \(N\subseteq L\subseteq M\) and \(\tau(L)=L\) for all \(\tau\in\cT\).

\emph{Step 1. The projection.} Let \(\varphi\in P(N)\) and \(\psi=\varphi\circ E\), with \(\Lambda\), \(\nn\), \(J\) and \(\Delta\). Since \(\psi\) is invariant under \(\alpha\), the operators \(u(t)\) commute with \(\Delta\), and \(u(t)\Lambda(x)=\Lambda(\alpha_t(x))\) for \(x\in\nn\). So by Lemma~\ref{l:ergodic}~(c) the operators \(\Delta^{it}\) commute with the commutant of \(N\cup JNJ\cup U(\cT)\), and
the hypothesis of Theorem~\ref{t:general} is satisfied for \(E\) and~\(\cT\). The theorem gives a normal conditional expectation \(F\) of \(M\) onto \(L\) with \(\Lambda(F(x))=p\Lambda(x)\) for \(x\in\nn\), and \(p\in u(G)''\), \(JpJ=p\). So \(p=\Theta(\hat p)\) with a projection \(\hat p\in L(G)\).

Let \(v\) be a finite dimensional representation of \(G\) and \(D_v=v(\hat p)H_v\). For a multiplet \(x\) of type \(v\) we have
\begin{equation}\label{e:multiplet}
F(x(\zeta))=x(v(\hat p)\zeta)\qquad(\zeta\in H_v).
\end{equation}
For let \(n\in\nn_\varphi\). Then \(x(\zeta)n\in\nn\) and \(u(t)\Lambda(x(\zeta)n)=\Lambda(x(v(t)\zeta)n)\). So \(\Lambda(F(x(\zeta))n)=p\Lambda(x(\zeta)n)=\Lambda(x(v(\hat p)\zeta)n)\), and this is true for all~\(n\).

\emph{Step 2. An equation for \(\hat p\).} We show that
\begin{equation}\label{e:grouplike}
\eps(\hat p)(\hat p\otimes1)=\hat p\otimes\hat p .
\end{equation}
Let \(v\) be irreducible, let \(x\ne0\) be a multiplet of type \(v\), let \((e_i)\) be an orthonormal basis of \(H_v\), and let \(\zeta\in D_v\). By \eqref{e:multiplet} \(x(\zeta)\in L\). Since \(p\) is the projection onto the closure of \(\Lambda(\nn\cap L)\), it commutes with~\(L\). So \(\hat p\) commutes with \(\pi(x(\zeta))\). From \(\lambda(t)\pi(x(\zeta))=\pi(x(v(t)\zeta))\lambda(t)\) we get
\[
\sum_i\pi(x(e_i))\,\hat p_i=\hat p\,\pi(x(\zeta))=\pi(x(\zeta))\,\hat p=\sum_i\langle\zeta,e_i\rangle\,\pi(x(e_i))\,\hat p,\qquad\hat p_i=(\omega_i\otimes\id)(\eps(\hat p)),
\]
where \(\omega_i(b)=\langle v(b)\zeta,e_i\rangle\). We claim that \(\hat p_i=\langle\zeta,e_i\rangle\hat p\) for all~\(i\). For this we show that \(\sum_i\pi(x(e_i))b_i=0\) with \(b_i\in L(G)\) implies \(b_i=0\). The element \(\pi(x(e_i))\) is given by the function \(s\mapsto x(v(s)^*e_i)=\sum_j\overline{v_{ij}(s)}\,x(e_j)\) with \(v_{ij}(s)=\langle v(s)e_j,e_i\rangle\), and the elements \(x(e_j)\) are linearly
independent. So \(\sum_i\overline{v_{ij}}\,b_i=0\) on \(L^2(G)\) for all~\(j\). We multiply by \(v_{lj}\) and take the sum over~\(j\). Since the matrices \((v_{ij}(s))\) are unitary, we get \(b_l=0\).

So \((v\otimes\id)(\eps(\hat p))(\zeta\otimes\eta)=\zeta\otimes\hat p\eta\) for \(\zeta\in D_v\) and \(\eta\in L^2(G)\). This is \eqref{e:grouplike} after application of \(v\otimes\id\), and it is true for all irreducible~\(v\).

\emph{Step 3. The subgroup.} A projection \(\hat p\ne0\) with \eqref{e:grouplike} is called group-like, and it is known that it belongs to a closed subgroup \cite[Section~1 and Theorem~4.3]{FK18}. The following argument is that of \cite[Lemma~3.16]{ILP98}; Izumi, Longo and Popa write that this lemma is essentially contained in a paper of J.~E.~Roberts of 1974. The map \(\lambda(t)\mapsto\varrho(t)\) extends to an isomorphism of \(L(G)\) onto the algebra that is generated by the right translations \((\varrho(t)f)(s)=f(st)\) of \(L^2(G)\). Let \(P\) be the projection that corresponds to~\(\hat p\). It maps the function \(s\mapsto\langle v(s)\zeta,\eta\rangle\) to \(s\mapsto\langle v(s)v(\hat p)\zeta,\eta\rangle\). Let \(A\) be the linear span of all functions
\(s\mapsto\langle v(s)\zeta,\eta\rangle\) with finite dimensional \(v\), \(\zeta\in D_v\) and \(\eta\in H_v\). This is a dense subspace of the range of~\(P\). It contains the constants, because \(1\in L\) and \eqref{e:multiplet} give \(D_v=H_v\) for the trivial representation. It is invariant under left translations. For \(\zeta\in D_v\) and \(\zeta'\in D_w\) equation \eqref{e:grouplike} gives
\[
(v\otimes w)(\eps(\hat p))(\zeta\otimes\zeta')=(v\otimes w)(\hat p\otimes\hat p)(\zeta\otimes\zeta')=\zeta\otimes\zeta',
\]
and so \(A\) is an algebra. Since \(JpJ=p\) and \(J\) commutes with \(u(G)\), the projection \(\hat p\) is fixed by the conjugate-linear automorphism of \(L(G)\) that fixes all \(\lambda(t)\). So \(P\) commutes with the complex conjugation, and \(A\) is invariant under it.

Let \(K\) be the set of all \(k\in G\) with \(f(sk)=f(s)\) for all \(f\in A\) and \(s\in G\). This is a closed subgroup. If \(f(s)=f(s')\) for all \(f\in A\), then \(f(rs)=f(rs')\) for all \(r\in G\), because \(A\) is invariant under left translations, and hence \(s^{-1}s'\in K\). So \(A\) is a subalgebra of \(C(G/K)\) that separates the points, and by the theorem of Stone and Weierstrass it is dense in \(C(G/K)\). Therefore the range of \(P\) is
\(L^2(G/K)\), and this is also the range of the projection \(\int_K\varrho(k)\,dk\). Hence \(\hat p=\int_K\lambda(k)\,dk\) and \(p=\int_Ku(k)\,dk\). So \(F(x)=\int_K\alpha_k(x)\,dk\) and \(L=M^K\).

\emph{Step 4. Uniqueness.} Let \(K\) be a closed subgroup and \(L=M^K\). Then \(p=\int_Ku(k)\,dk\). If \(\alpha_t(x)=x\) for all \(x\in M^K\), then \(u(t)p=p\) and \(\lambda(t)\hat p=\hat p\) for \(\hat p=\int_K\lambda(k)\,dk\). So the translate of the Haar measure of \(K\) by \(t\) is the same measure, and \(t\in K\). Hence \(K\) is determined by~\(M^K\).

Finally let \(F'\) be a normal conditional expectation of \(M\) onto \(L=M^K\) that commutes with all \(\tau\in\cT\), and let \(F(x)=\int_K\alpha_k(x)\,dk\). The support of \(F'\) is fixed by \(\cT\), and so \(F'\) is faithful. Let \(\chi\in P(L)\) and \(w_s=[D(\chi\circ F'):D(\chi\circ F)]_s\). The modular automorphism groups of \(\chi\circ F'\) and \(\chi\circ F\) agree on~\(L\). So \(w_s\) commutes with \(L\), and
by the chain rule it does not depend on~\(\chi\). For \(\tau\in\cT\) and \(\chi'=\chi\circ\tau^{-1}\) we get \(\tau(w_s)=[D(\chi'\circ F'):D(\chi'\circ F)]_s=w_s\). So the elements \(w_s\) are numbers \(c^{is}\) with \(c>0\), and \(\chi\circ F'=c\,\chi\circ F\). Both weights are equal to \(\chi\) on~\(L\). So \(c=1\) and \(F'=F\).\qed

\subsection{Proof of Corollary~\ref{cor:G}}

For a closed subgroup \(K\) we have \(M^K=M\cap u(K)'\), and so
\[
\Theta(M\rtimes_\alpha K)=M\vee u(K)''=J\bigl(M'\vee u(K)''\bigr)J=J(M^K)'J=(JM^KJ)' .
\]
Let \(R\) be a von Neumann algebra with \(\pi(M)\subseteq R\subseteq S\) that is invariant under all \(\tau\otimes\id\), and let \(L=J\Theta(R)'J\). From \(M\subseteq\Theta(R)\subseteq\Theta(S)=(JNJ)'\) we get \(N\subseteq L\subseteq M\). Since \(\Theta\circ(\tau\otimes\id)=\Ad U(\tau)\circ\Theta\) and \(U(\tau)\) commutes with \(J\), we have \(\tau(L)=L\) for \(\tau\in\cT\). So \(L=M^K\) with a closed subgroup \(K\), and
\(\Theta(R)=(JLJ)'=\Theta(M\rtimes_\alpha K)\). Conversely all \(M\rtimes_\alpha K\) have the required properties, and \(M\rtimes_\alpha K\) determines \(M^K\) and~\(K\).\qed

\begin{example}\label{x:ergodic}
(a) \emph{Translations.} Let \(M_0\) be a von Neumann algebra with an ergodic group of automorphisms, for example a factor with its inner automorphisms, let \(M=L^\infty(G)\vnt M_0\), and let \(\alpha\) be the action of \(G\) by the left translations of the first factor. Let \(\cT\) be generated by the right translations of the first factor and by the automorphisms \(\id\otimes\tau_0\), where \(\tau_0\) runs through the ergodic group of automorphisms of~\(M_0\). The relative commutant of \(M^G=1\otimes M_0\) is
\(L^\infty(G)\vnt Z(M_0)\), and so it is not \(\CC\) if \(G\ne\{e\}\). But the hypothesis of Theorem~\ref{thm:G} is satisfied. The algebras between \(1\otimes M_0\) and \(M\) that are invariant under \(\cT\) are \(L^\infty(K\backslash G)\vnt M_0\) with the closed subgroups \(K\) of~\(G\). Without \(\cT\) there are others, for example \(B\vnt M_0\) for every von Neumann subalgebra
\(B\) of~\(L^\infty(G)\). For \(M_0=\CC\) this is a theorem of Takesaki and Tatsuuma \cite{TT71}, who proved it for all locally compact groups.

(b) \emph{Group extensions in ergodic theory.} Let \(S_0\) be an invertible transformation of a standard probability space \((Y,\nu)\) that preserves \(\nu\), let \(G\) have a countable base, and let \(c:Y\to G\) be measurable. The transformation \((y,g)\mapsto(S_0y,c(y)g)\) of \(Y\times G\) commutes with the right translations by elements of~\(G\). If it is ergodic, then the theorem applies to
\(M=L^\infty(Y\times G)\) and the group \(\cT\) that is generated by this transformation. Here \(M^G=L^\infty(Y)\), and the invariant von Neumann algebras between \(L^\infty(Y)\) and \(L^\infty(Y\times G)\) are the algebras \(L^\infty(Y\times G/K)\) with closed subgroups \(K\) of~\(G\). This is well known.
\end{example}

\section{The splitting theorem}\label{sec:splitting}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
For \(x\in N\vnt B\) and \(\omega\in N_*\) let \((\omega\otimes\id)(x)\in B\) be the slice of~\(x\). It is enough to show that \(1\otimes(\omega\otimes\id)(x)\in L\) for \(x\in L\) and \(\omega\in N_*\). For then the slices of \(x\) belong to \(B_0\), and this implies \(x\in N\vnt B_0\).

\emph{Step 1. The modular objects.} First let \(\varphi\) and \(\theta\) be faithful normal states on \(N\) and \(B\), with the vectors \(\xi_\varphi=\Lambda_\varphi(1)\in H_\varphi\) and \(\xi_\theta=\Lambda_\theta(1)\in H_\theta\). We apply Lemma~\ref{l:first} to the conditional expectation \(\id\otimes\theta\) of \(N\vnt B\) onto \(N\otimes1\) and the state \(\varphi\otimes\theta\). Here \(H=H_\varphi\otimes H_\theta\),
\(J=J_\varphi\otimes J_\theta\) and \(\Delta^{is}=\Delta_\varphi^{is}\otimes\Delta_\theta^{is}\), and the state belongs to the vector \(\xi=\xi_\varphi\otimes\xi_\theta\). Since \(N\) is a factor, \(N\) and \(J_\varphi NJ_\varphi=N'\) generate \(B(H_\varphi)\). So by (a) \(H_L=H_\varphi\otimes K\) with a closed subspace \(K\) of \(H_\theta\), and \(\xi_\theta\in K\) because \(\xi\in H_L\). By (b)
\((\Delta_\varphi^{-is}\otimes1)\Delta_L^{is}\) commutes with \(B(H_\varphi)\otimes1\). Hence
\[
\Delta_L^{is}=\Delta_\varphi^{is}\otimes c^{is},\qquad J_L=J_\varphi\otimes j
\]
with a positive, injective, self-adjoint operator \(c\) on \(K\) and a conjugate-linear isometric involution \(j\) of~\(K\); the second equation follows in the same way from~(a). Since \(\Delta_L^{is}\xi=\xi=J_L\xi\), we have \(c^{is}\xi_\theta=\xi_\theta=j\xi_\theta\).

\emph{Step 2. Two algebras on \(K\).} We write \(L_1\) for the algebra \(L\) on \(H_L\). Let \(B_1\) be the von Neumann algebra on \(K\) that is generated by the operators \((\omega\otimes\id)(x)\) with \(x\in L_1\) and \(\omega\in B(H_\varphi)_*\), and let \(B_2\) be the algebra of all \(b\in B(K)\) with \(1\otimes b\in L_1\). Then \(B_2\subseteq B_1\). An operator \(1\otimes d\) with
\(d\in B(K)\) commutes with \(L_1\) if and only if \(d\in B_1'\). By Tomita's theorem the commutant of \(L_1\) is \(J_LL_1J_L\). So \(d\in B_1'\) if and only if \(1\otimes jdj\in L_1\), that is, \(jdj\in B_2\). Hence
\begin{equation}\label{e:splitting}
B_1'=jB_2j,\qquad B_2'=jB_1j .
\end{equation}
The operators in \(B_1\) are restrictions to \(K\) of elements of~\(B\). So \(\xi_\theta\) is separating for~\(B_1\). Hence \(\xi_\theta=j\xi_\theta\) is separating for \(jB_1j=B_2'\), and it is cyclic for~\(B_2\). For \(b\in B_2\) we have
\[
\xi_\varphi\otimes b^*\xi_\theta=J_L\Delta_L^{1/2}(\xi_\varphi\otimes b\xi_\theta)=\xi_\varphi\otimes jc^{1/2}b\xi_\theta .
\]
The space \(B_2\xi_\theta\) is dense in \(K\), and it is invariant under \(c^{is}\), because \(1\otimes c^{is}bc^{-is}=\Delta_L^{is}(1\otimes b)\Delta_L^{-is}\in L_1\) for \(b\in B_2\). So it is a core for~\(c^{1/2}\), and \(jc^{1/2}\) is the closure of the map \(b\xi_\theta\mapsto b^*\xi_\theta\), \(b\in B_2\). Therefore \(j\) is the modular conjugation of \(B_2\) for the vector
\(\xi_\theta\), and \(B_2'=jB_2j\) by Tomita's theorem. With \eqref{e:splitting} we get \(B_1'=B_2'\) and \(B_1=B_2\).

Now let \(x\in L\), \(\omega\in N_*\) and \(b=(\omega\otimes\id)(x)\in B\). The restriction of \(b\) to \(K\) belongs to \(B_1=B_2\). So there is a \(y\in L\) that is equal to \(1\otimes b\) on~\(H_L\). Since \(\xi\in H_L\) is separating for \(N\vnt B\), it follows that \(1\otimes b=y\in L\).

\emph{Step 3. Arbitrary \(B\).} Let \(N\) still have the faithful normal state \(\varphi\), and let \(B\) be an arbitrary von Neumann algebra on a Hilbert space~\(K_0\). Let \(x\in L\). Let \(B_x\subseteq B\) be the von Neumann algebra that is generated by the slices \((\omega\otimes\id)(x)\) with \(\omega\in N_*\), and let \(L_x\subseteq L\) be generated by \(N\otimes1\) and~\(x\). Then
\(L_x\subseteq N\vnt B_x\). Let \(\zeta\in K_0\). The vector \(x(\xi_\varphi\otimes\zeta)\) belongs to \(H_\varphi\otimes K_1\) with a separable subspace \(K_1\) of~\(K_0\). So \((\omega\otimes\id)(x)\zeta\in K_1\) for the functionals \(\omega(y)=\langle y\xi_\varphi,\eta\rangle\) with \(\eta\in H_\varphi\), and since these span a dense subspace of \(N_*\), it is true for all \(\omega\in N_*\). The same argument
applies to~\(x^*\). By iteration we find that \(\zeta\) belongs to a separable subspace that is invariant under~\(B_x\). Therefore the projections \(q\in B_x'\) with separable range form a directed set with the supremum~\(1\). For such a \(q\) the algebra \(B_xq\) on \(qK_0\) has a faithful normal state. The operator \(1\otimes q\) commutes with \(L_x\), and \(L_x(1\otimes q)\) is a von Neumann algebra between
\(N\otimes q\) and \(N\vnt B_xq\). Let \(b=(\omega\otimes\id)(x)\). By Step~2 there is a \(y_q\in L_x\) with \(y_q(1\otimes q)=1\otimes bq\), and we can choose it with \(\|y_q\|\le\|b\|\). If \(y\) is a \(\sigma\)-weak limit point of the \(y_q\), then \(y(1\otimes q)=1\otimes bq\) for all~\(q\). So \(1\otimes b=y\in L\).

\emph{Step 4. Arbitrary \(N\).} Now let \(N\) be an arbitrary factor. Let \(e\ne0\) be a projection of \(N\) such that \(eNe\) has a faithful normal state. The algebra \((e\otimes1)L(e\otimes1)\) lies between \(eNe\otimes1\) and \(eNe\vnt B\). So by Step~3 \(e\otimes(\omega\otimes\id)(x)\in L\) for all \(x\in L\) and all \(\omega\in N_*\) with \(\omega(y)=\omega(eye)\). The factor \(N\) contains partial isometries \(v_i\)
with \(v_i^*v_i\le e\) and \(\sum_iv_iv_i^*=1\). Hence for \(b=(\omega\otimes\id)(x)\)
\[
1\otimes b=\sum_i(v_i\otimes1)(e\otimes b)(v_i^*\otimes1)\in L .
\]
We can replace \(x\) by \((a\otimes1)x(d\otimes1)\) with \(a,d\in N\). So \(1\otimes(\omega\otimes\id)(x)\in L\) for all functionals of the form \(\omega(y)=\omega_0(eayde)\) with \(\omega_0\in N_*\) and \(a,d\in N\). They span a norm dense subspace of \(N_*\), because in a factor \(eayde=0\) for all \(a,d\in N\) implies \(y=0\).
\end{proof}

\end{document}